\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Network Flows: Weak Duality, Residual Networks, Augmenting Paths, and the Ford--Fulkerson Max-Flow Min-Cut Theorem in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 25, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, dependency-free Lean~4.37.1 formalization (\texttt{MaxFlowMinCut.lean}, namespace \texttt{NetworkFlows}) of the classical theory of single-commodity network flows on finite directed graphs with non-negative integer capacities. Built from first principles with zero Mathlib or external imports, we define finite integer sums over $\mathrm{Fin}\,n$, prove linearity, index swapping, and skew-symmetry cancellation, and formalize: (i) finite flow networks, skew-symmetric feasible flows, canonical extraction of non-negative edge flows $g(u,v) = \max(0, f(u,v))$, and $s$--$t$ cuts; (ii) the Flow--Cut Net Value Lemma in both skew-symmetric and non-negative difference forms, Weak Duality, and the equal-value/capacity optimality certificate; (iii) residual networks, residual reachability, loop erasure transforming arbitrary residual walks into simple augmenting paths, and bottleneck path augmentation preserving feasibility while strictly increasing flow value by $\delta \ge 1$; (iv) the augmenting-path characterization of maximum flows and the Ford--Fulkerson Max-Flow Min-Cut Theorem via the residual-reachable cut; (v) termination in at most $\mathrm{cutCap}(N, \{s\})$ augmentation steps and the Integrality Theorem (in both skew-symmetric and non-negative $\mathbb{N}$-valued formulations); and (vi) a concrete 4-vertex diamond example with source-cut capacity $8$ and optimal flow/minimum-cut value $5$, verified without \texttt{native\_decide}. All 23 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, and only the standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}).
\end{abstract}


\section{Introduction}
The Max-Flow Min-Cut Theorem of Ford and Fulkerson \cite{ford1956} and Elias, Feinstein, and Shannon \cite{elias1956} is a cornerstone of combinatorial optimization and algorithm design. It equates the maximum value of a feasible $s$--$t$ flow in a capacitated directed network to the minimum capacity of an $s$--$t$ cut separating the source from the sink, while the augmenting-path method simultaneously yields a constructive optimality certificate and an integrality guarantee for integer capacities \cite{cormen2022,schrijver2003}.

This paper accompanies a single-file Lean~4.37.1 formalization (\texttt{MaxFlowMinCut.lean}, namespace \texttt{NetworkFlows}) with zero Mathlib or external package dependencies. Every definition and theorem is checked directly against the Lean~4.37.1 kernel; the verbatim verification output and \texttt{\#print axioms} audit are archived in \texttt{anc/verification.log}.

\section{Finite Sums, Flow Networks, and Weak Duality}

We work directly over the finite type $\mathrm{Fin}\,n$ without importing Mathlib's \texttt{Finset} library. The recursive sum operator $\mathrm{sumFin} : (\mathrm{Fin}\,n \to \mathbb{Z}) \to \mathbb{Z}$ peels off the last element $\mathrm{Fin.last}\,n$ at each step. From this definition we establish congruence, additivity, subtraction, negation, monotonicity, indicator evaluation (\texttt{sumFin\_ite\_eq}), double-sum exchange (\texttt{sumFin\_swap}), and vanishing of double sums over skew-symmetric kernels (\texttt{sumFin\_skew\_zero}). For a Boolean subset $S : \mathrm{Fin}\,n \to \mathsf{Bool}$, we set $\mathrm{sumSet}(S, f) := \mathrm{sumFin}(\lambda u.\,\text{if } S(u) \text{ then } f(u) \text{ else } 0)$ and prove partition splitting (\texttt{sumSet\_split}), internal skew-symmetry cancellation (\texttt{sumSet\_skew\_zero}), and singleton collapse (\texttt{sumSet\_single\_zero}).

\begin{definition}[Flow Networks, Skew-Symmetric Flows, and Cuts]
A \emph{flow network} $N = (\mathrm{cap}, s, t)$ on $\mathrm{Fin}\,n$ (\texttt{FlowNetwork n}) consists of a capacity matrix $\mathrm{cap} : \mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \mathbb{N}$ and distinct vertices $s, t \in \mathrm{Fin}\,n$ ($s \neq t$). Write $\mathrm{netOut}(f, v) := \sum_w f(v, w)$ and $\mathrm{netIn}(f, v) := \sum_u f(u, v)$.
\begin{itemize}
\item A function $f : \mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \mathbb{Z}$ is a \emph{feasible flow} (\texttt{IsFlow N f}) if it is skew-symmetric ($f(u,v) = -f(v,u)$), satisfies the capacity bound ($f(u,v) \le \mathrm{cap}(u,v)$), and conserves flow at every internal vertex ($\mathrm{netOut}(f, v) = 0$ for all $v \notin \{s, t\}$). Note that skew-symmetry immediately gives $f(u,u) = 0$, $-\mathrm{cap}(v,u) \le f(u,v)$, and $\mathrm{netIn}(f, v) = -\mathrm{netOut}(f, v)$.
\item The \emph{flow value} is $\mathrm{flowVal}(N, f) := \mathrm{netOut}(f, s)$. By \texttt{sumFin\_skew\_zero}, this also equals $\mathrm{netIn}(f, t)$ (\texttt{flowVal\_eq\_netIn\_sink}).
\item An \emph{$s$--$t$ cut} (\texttt{IsCut N S}) is a predicate $S : \mathrm{Fin}\,n \to \mathsf{Bool}$ with $S(s) = \mathsf{true}$ and $S(t) = \mathsf{false}$. Its \emph{capacity} is $\mathrm{cutCap}(N, S) := \sum_{u \in S}\sum_{v \notin S} \mathrm{cap}(u, v)$, and its \emph{cut flow} is $\mathrm{cutFlow}(f, S) := \sum_{u \in S}\sum_{v \notin S} f(u, v)$.
\end{itemize}
\end{definition}

The zero flow (\texttt{zeroFlow N}) is always feasible with value $0$. Moreover, skew-symmetric flows naturally encode non-negative edge flows via $g(u, v) := \max(0, f(u, v))$ (\texttt{toNonNegFlow f}), which satisfies $0 \le g(u, v) \le \mathrm{cap}(u, v)$ (\texttt{toNonNegFlow\_le\_cap}) and $g(u, v) - g(v, u) = f(u, v)$ (\texttt{toNonNegFlow\_sub}), while handling antiparallel edges seamlessly.

\begin{lemma}[Flow--Cut Net Value Lemma]
Let $f$ be a feasible flow in $N$ and let $S$ be any $s$--$t$ cut. Then:
\begin{enumerate}
\item $\mathrm{flowVal}(N, f) = \sum_{u \in S} \sum_{v \notin S} f(u, v)$ (\texttt{flowVal\_eq\_cutFlow});
\item letting $g = \mathrm{toNonNegFlow}(f)$, $\mathrm{flowVal}(N, f) = \sum_{u \in S} \sum_{v \notin S} \bigl(g(u, v) - g(v, u)\bigr)$ (\texttt{flowVal\_eq\_netCut}).
\end{enumerate}
\end{lemma}
\begin{proof}
Since $s \in S$, $t \notin S$, and $\mathrm{netOut}(f, u) = 0$ for every $u \in S \setminus \{s\}$, singleton collapse gives $\sum_{u \in S} \mathrm{netOut}(f, u) = \mathrm{netOut}(f, s) = \mathrm{flowVal}(N, f)$. Splitting the inner sum over $v \in S$ and $v \notin S$ produces $\sum_{u \in S}\sum_{v \in S} f(u, v) + \mathrm{cutFlow}(f, S)$. The first term vanishes by \texttt{sumSet\_skew\_zero}, yielding (1). Replacing each $f(u, v)$ by $g(u, v) - g(v, u)$ via \texttt{toNonNegFlow\_sub} yields (2).
\end{proof}

\begin{theorem}[Weak Duality and Optimality Certificate]
For every feasible flow $f$ and every $s$--$t$ cut $S$ in $N$:
\begin{enumerate}
\item $\mathrm{flowVal}(N, f) \le \mathrm{cutCap}(N, S)$ (\texttt{weak\_duality}). In particular, $\mathrm{flowVal}(N, f) \le \mathrm{cutCap}(N, \{s\})$ (\texttt{flowVal\_le\_sourceCutCap}).
\item If $\mathrm{flowVal}(N, f) = \mathrm{cutCap}(N, S)$, then $f$ is a maximum flow (\texttt{IsMaxFlow N f}) and $S$ is a minimum $s$--$t$ cut (\texttt{IsMinCut N S}) (\texttt{optimal\_of\_eq\_cut}).
\end{enumerate}
\end{theorem}
\begin{proof}
By \texttt{flowVal\_eq\_cutFlow}, $\mathrm{flowVal}(N, f) = \sum_{u \in S}\sum_{v \notin S} f(u, v) \le \sum_{u \in S}\sum_{v \notin S} \mathrm{cap}(u, v) = \mathrm{cutCap}(N, S)$ using the capacity bound $f(u, v) \le \mathrm{cap}(u, v)$ term by term. Part (2) follows directly by applying (1) against arbitrary feasible flows and cuts.
\end{proof}

\section{Residual Networks, Loop Erasure, and Augmentation}

\begin{definition}[Residual Capacity and Reachability]
For a feasible flow $f$ in $N$, the \emph{residual capacity} of directed pair $(u, v)$ is $\mathrm{resCap}(N, f, u, v) := \mathrm{cap}(u, v) - f(u, v)$. By \texttt{toNonNegFlow\_sub}, this agrees with the non-negative formulation $(\mathrm{cap}(u, v) - g(u, v)) + g(v, u)$ (\texttt{resCap\_eq\_nonneg\_formula}) and is always non-negative (\texttt{resCap\_nonneg}). Define \emph{residual reachability} $\mathrm{ResReach}(N, f, u, v)$ inductively as the reflexive--transitive closure of the strict residual edge relation $\mathrm{resCap}(N, f, x, y) > 0$. Let $S_f := \{v \in \mathrm{Fin}\,n : \mathrm{ResReach}(N, f, s, v)\}$ (\texttt{resCut N f}).
\end{definition}

When $t$ is unreachable from $s$ in the residual network, $S_f$ is immediately an $s$--$t$ cut (\texttt{resCut\_isCut\_of\_not\_reach}). Furthermore, for any edge $(u, v)$ with $u \in S_f$ and $v \notin S_f$, we must have $\mathrm{resCap}(N, f, u, v) \le 0$ and thus $f(u, v) = \mathrm{cap}(u, v)$, giving $\mathrm{flowVal}(N, f) = \mathrm{cutCap}(N, S_f)$ (\texttt{flowVal\_eq\_cutCap\_of\_no\_reach}).

To pass between reachability and concrete augmenting paths, we represent a path as a vertex list $p : \mathrm{List}\,(\mathrm{Fin}\,n)$ with consecutive directed edges $\mathrm{pathEdges}(p)$. A \emph{simple augmenting path} (\texttt{IsAugPath N f p}) satisfies: $p$ is duplicate-free (\texttt{Nodup}), starts at $s$, ends at $t$, and every consecutive edge $(u, v) \in \mathrm{pathEdges}(p)$ has $\mathrm{resCap}(N, f, u, v) > 0$.

\begin{lemma}[Cycle Erasure and Path Extraction]
Given any vertex list $vs$, the recursive procedure \texttt{simplifyWalk} uses \texttt{dropToLast} (jumping to the last occurrence of a repeated vertex) to produce a duplicate-free list with the exact same \texttt{head?} and \texttt{getLast?}, whose consecutive edges form a subset of $\mathrm{pathEdges}(vs)$ (\texttt{simplifyWalk\_spec}). Consequently, $\mathrm{ResReach}(N, f, s, t)$ holds if and only if there exists a simple augmenting path from $s$ to $t$ (\texttt{resReach\_iff\_exists\_augPath}).
\end{lemma}

For a simple augmenting path $p$, its \emph{bottleneck} $\delta := \mathrm{bottleneck}(N, f, p)$ is the minimum of $\mathrm{resCap}(N, f, u, v)$ over all edges $(u, v) \in \mathrm{pathEdges}(p)$. Since $s \neq t$, $\mathrm{pathEdges}(p)$ is non-empty (\texttt{augPath\_edges\_ne\_nil}), so $\delta \ge 1$ (\texttt{bottleneck\_pos}) and $\delta \le \mathrm{resCap}(N, f, u, v)$ along every edge of $p$ (\texttt{bottleneck\_le}).

Define single-edge augmentation \texttt{augmentEdge f u v delta} by adding $\delta$ to $(u, v)$ and subtracting $\delta$ from $(v, u)$, and define \texttt{augmentFlow f p delta} by folding \texttt{augmentEdge} over $\mathrm{pathEdges}(p)$.

\begin{proposition}[Feasibility and Strict Progress of Augmentation]
Let $f$ be a feasible flow and $p$ a simple augmenting path with bottleneck $\delta = \mathrm{bottleneck}(N, f, p) \ge 1$. Write $f' = \mathrm{augmentFlow}(f, p, \delta)$. Then:
\begin{enumerate}
\item $f'$ is a feasible skew-symmetric flow (\texttt{augmentFlow\_isFlow});
\item $\mathrm{flowVal}(N, f') = \mathrm{flowVal}(N, f) + \delta$ (\texttt{flowVal\_augmentFlow}).
\end{enumerate}
Consequently, no maximum flow admits a simple augmenting path (\texttt{no\_augPath\_of\_maxFlow}).
\end{proposition}
\begin{proof}
Since $p$ is duplicate-free, every edge $(u, v) \in \mathrm{pathEdges}(p)$ has $u \neq v$, so each \texttt{augmentEdge} preserves skew-symmetry (\texttt{augmentEdges\_skew}). Moreover, for $p = u :: v :: \mathrm{rest}$, neither $(u, v)$ nor $(v, u)$ appears in $\mathrm{pathEdges}(v :: \mathrm{rest})$ (\texttt{mem\_pathEdges\_fst\_mem}), so augmenting the tail leaves $(u, v)$ untouched (\texttt{augmentEdges\_unchanged}); adding $\delta \le \mathrm{resCap}(N, f, u, v)$ yields $f'(u, v) \le \mathrm{cap}(u, v)$, while subtracting $\delta \ge 0$ on $(v, u)$ only decreases $f(v, u)$. Finally, \texttt{netOut\_augmentEdge} telescopes across $p$ (\texttt{netOut\_augmentFlow}) to give $\mathrm{netOut}(f', w) = \mathrm{netOut}(f, w) + \mathbf{1}_{w=s}\delta - \mathbf{1}_{w=t}\delta$, preserving conservation at all $w \notin \{s, t\}$ and increasing $\mathrm{flowVal}$ by $\delta$ (since $s \neq t$).
\end{proof}

\section{Ford--Fulkerson, Termination, and Integrality}

Combining the residual-cut saturation lemma with the feasibility and progress properties of augmentation yields the main structural theorems.

\begin{theorem}[Ford--Fulkerson Max-Flow Min-Cut Theorem \cite{ford1956}]
Let $f$ be a feasible flow in $N$.
\begin{enumerate}
\item If there is no simple augmenting path from $s$ to $t$ in the residual network of $(N, f)$, then $S_f = \mathrm{resCut}(N, f)$ is an $s$--$t$ cut satisfying $\mathrm{flowVal}(N, f) = \mathrm{cutCap}(N, S_f)$, $f$ is a maximum flow, and $S_f$ is a minimum $s$--$t$ cut (\texttt{ford\_fulkerson\_max\_flow\_min\_cut}).
\item $f$ is a maximum flow if and only if there is no simple $s$--$t$ augmenting path in its residual network (\texttt{max\_flow\_iff\_no\_aug\_path}).
\end{enumerate}
\end{theorem}

We formalize execution of the Ford--Fulkerson algorithm as an inductive relation \texttt{AugChain N k f f'} recording a sequence of $k$ bottleneck augmentations along simple augmenting paths from $f$ to $f'$.

\begin{theorem}[Termination, Step Bound, and Integrality]
For every finite network $N$ with $\mathbb{N}$-valued capacities:
\begin{enumerate}
\item Starting from any feasible integer flow $f$ with $\mathrm{cutCap}(N, \{s\}) - \mathrm{flowVal}(N, f) \le m$, there exist $k \le m$ and $f'$ such that $\mathrm{AugChain}(N, k, f, f')$, $\mathrm{flowVal}(N, f') = \mathrm{cutCap}(N, S_{f'})$, $f'$ is a maximum flow, and $S_{f'}$ is a minimum cut (\texttt{ford\_fulkerson\_terminates\_from}).
\item Starting from $\mathrm{zeroFlow}(N)$, there exist $k \le \mathrm{cutCap}(N, \{s\})$, a skew-symmetric integer flow $f$, and an $s$--$t$ cut $S$ with $\mathrm{AugChain}(N, k, \mathrm{zeroFlow}(N), f)$, $\mathrm{IsMaxFlow}(N, f)$, $\mathrm{IsMinCut}(N, S)$, and $\mathrm{flowVal}(N, f) = \mathrm{cutCap}(N, S)$ (\texttt{exists\_integral\_max\_flow}, \texttt{maxFlow\_eq\_minCut}).
\item Extracting $g = \mathrm{toNonNegFlow}(f)$ yields a non-negative integral flow $g : \mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \mathbb{N}$ satisfying $0 \le g(u, v) \le \mathrm{cap}(u, v)$, flow conservation at all internal vertices, and net flow across a minimum cut $S$ equal to $\mathrm{cutCap}(N, S)$ (\texttt{exists\_nonneg\_integral\_max\_flow}).
\end{enumerate}
\end{theorem}
\begin{proof}
Part (1) proceeds by induction on $m$. By \texttt{Classical.em}, either no augmenting path exists---in which case \texttt{ford\_fulkerson\_max\_flow\_min\_cut} terminates immediately with $k = 0$---or a simple augmenting path $p$ exists with bottleneck $\delta \ge 1$. Augmenting produces a feasible flow $f_1$ with $\mathrm{flowVal}(N, f_1) \ge \mathrm{flowVal}(N, f) + 1$. Since $\mathrm{flowVal}(N, f_1) \le \mathrm{cutCap}(N, \{s\})$ by weak duality, the case $m = 0$ is contradictory, and for $m + 1$ the remaining gap drops to at most $m$, allowing application of the induction hypothesis. Parts (2) and (3) follow by instantiating (1) at $f = \mathrm{zeroFlow}(N)$ (which has value $0$) and applying \texttt{toNonNegFlow}.
\end{proof}

\section{Worked 4-Vertex Diamond Example}

To exercise the definitions on a concrete instance using pure kernel reduction (without \texttt{native\_decide}), Section~8 of \texttt{MaxFlowMinCut.lean} defines the 4-vertex network \texttt{diamondNet} with $s = 0$, $t = 3$, and directed capacities $(0,1) \mapsto 4$, $(0,2) \mapsto 4$, $(1,2) \mapsto 1$, $(1,3) \mapsto 2$, and $(2,3) \mapsto 3$. The singleton cut $\{s\}$ has capacity $8$ (\texttt{diamond\_sourceCut\_cap}), whereas the skew-symmetric flow \texttt{diamondFlow} sending $2$ units along $0 \to 1 \to 3$ and $3$ units along $0 \to 2 \to 3$ is feasible (\texttt{diamondFlow\_isFlow}) with value $5$ (\texttt{diamondFlow\_value}), matching the cut $S = \{0, 1, 2\}$ of capacity $5$ (\texttt{diamondMinCut\_cap}). By \texttt{optimal\_of\_eq\_cut}, both are kernel-certified optimal (\texttt{diamond\_optimal}).

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{MaxFlowMinCut.lean} (1{,}327 lines, 53{,}475 bytes) were checked by Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide} calls, and zero custom axioms. Table~\ref{tab:axioms} lists all 23 \texttt{\#print axioms} checks archived verbatim in \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Double-sum skew cancellation & \texttt{sumFin\_skew\_zero} & \texttt{propext, Classical.choice, Quot.sound} \\
Subset skew cancellation & \texttt{sumSet\_skew\_zero} & \texttt{propext, Classical.choice, Quot.sound} \\
Zero flow feasible & \texttt{zeroFlow\_isFlow} & \texttt{propext, Classical.choice, Quot.sound} \\
Value equals sink net inflow & \texttt{flowVal\_eq\_netIn\_sink} & \texttt{propext, Classical.choice, Quot.sound} \\
Flow--cut identity (skew) & \texttt{flowVal\_eq\_cutFlow} & \texttt{propext, Classical.choice, Quot.sound} \\
Flow--cut net value (non-neg.) & \texttt{flowVal\_eq\_netCut} & \texttt{propext, Classical.choice, Quot.sound} \\
Weak duality & \texttt{weak\_duality} & \texttt{propext, Classical.choice, Quot.sound} \\
Optimality certificate & \texttt{optimal\_of\_eq\_cut} & \texttt{propext, Classical.choice, Quot.sound} \\
Residual capacity equivalence & \texttt{resCap\_eq\_nonneg\_formula} & \texttt{propext, Classical.choice, Quot.sound} \\
No-reach cut saturation & \texttt{flowVal\_eq\_cutCap\_of\_no\_reach} & \texttt{propext, Classical.choice, Quot.sound} \\
Loop erasure specification & \texttt{simplifyWalk\_spec} & \texttt{propext, Classical.choice, Quot.sound} \\
Reachability iff simple path & \texttt{resReach\_iff\_exists\_augPath} & \texttt{propext, Classical.choice, Quot.sound} \\
Positive bottleneck & \texttt{bottleneck\_pos} & \texttt{propext, Classical.choice, Quot.sound} \\
Augmentation preserves flow & \texttt{augmentFlow\_isFlow} & \texttt{propext, Classical.choice, Quot.sound} \\
Augmentation value increase & \texttt{flowVal\_augmentFlow} & \texttt{propext, Classical.choice, Quot.sound} \\
Max flow has no aug.\ path & \texttt{no\_augPath\_of\_maxFlow} & \texttt{propext, Classical.choice, Quot.sound} \\
Ford--Fulkerson theorem & \texttt{ford\_fulkerson\_max\_flow\_min\_cut} & \texttt{propext, Classical.choice, Quot.sound} \\
Augmenting-path char. & \texttt{max\_flow\_iff\_no\_aug\_path} & \texttt{propext, Classical.choice, Quot.sound} \\
Termination from any flow & \texttt{ford\_fulkerson\_terminates\_from} & \texttt{propext, Classical.choice, Quot.sound} \\
Termination \& integrality & \texttt{exists\_integral\_max\_flow} & \texttt{propext, Classical.choice, Quot.sound} \\
Max-flow min-cut equality & \texttt{maxFlow\_eq\_minCut} & \texttt{propext, Classical.choice, Quot.sound} \\
Non-neg.\ integral max flow & \texttt{exists\_nonneg\_integral\_max\_flow} & \texttt{propext, Classical.choice, Quot.sound} \\
4-vertex diamond optimality & \texttt{diamond\_optimal} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of \texttt{MaxFlowMinCut.lean} (namespace \texttt{NetworkFlows}; verbatim log in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}